\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Intersection queries on polynomial zero sets}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={An Exponential Hierarchy for Intersection Queries on Polynomial Zero Sets},
  pdfkeywords={query complexity, finite fields, reconstruction, polynomial degree, discrepancy}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{remark*}{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em}
\allowdisplaybreaks[2]
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Cand}{\mathcal{C}}
\newcommand{\Set}{\mathcal{Z}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\wt}{\operatorname{wt}}
\begin{document}
\title{An Exponential Hierarchy for Intersection Queries\\[2pt]on Polynomial Zero Sets}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\vspace{-2em}
\begin{abstract}
An intersection query asks whether the common zero set of a
polynomial system meets an unknown target. For each fixed finite
field $\F_q$ and integer $n\ge2$, we construct a known set $D$ and a
family of one-point extensions in dimension $d$. Every target is
defined by at most $d$ equations of degree at most $n$ in the
observed coordinates. At query degree at most $n-1$, deciding
whether a point was added requires exponentially many queries at
any fixed error $\eps<1/2$, even in expectation on $D$ and with
full adaptivity and arbitrarily many equations per query. At
degree $n$, one explicit batch of $O(d)$ single-equation queries
recovers the target exactly. The construction exposes products
within each block of variables. This preserves a discrepancy bound
for the weaker tests and makes a direct decoder possible at degree
$n$. We also determine the deterministic decision cost in several
parameter ranges, attain the binary information bound on a variant,
and give quadratic targets requiring $\Omega_{q,\eps}(q^{d/4})$
affine queries over $\F_q$.
\end{abstract}

\noindent\textbf{Keywords.} Intersection queries, finite fields,
polynomial degree, exact reconstruction, multiparty discrepancy.

\section{One extra point}\label{sec:main}

Suppose an observer knows a set $D$ and suspects that a single new point
has appeared. An experiment specifies a set $W$ and reports whether
$W$ meets the current set. Any experiment meeting $D$ gives the same
answer with or without the extra point. How hard is it to find enough
experiments that avoid $D$ yet reach the possible new points?

We restrict the equations defining an experiment. Even for a fixed
target description degree, changing the query degree by one can
matter more than allowing any number of adaptive rounds. We prove
this at every pair of consecutive positive degrees.

\subsection{Model and main theorem}

Let $q$ be a prime power. Write $\Set_r(d)$ for the sets of common
zeros in $\F_q^d$ of finite lists of polynomials over $\F_q$ of total
degree at most $r$. The empty list defines the whole space. The
polynomials involve only the $d$ displayed coordinates. In particular,
there is no existential quantifier over additional coordinates.

A query of degree at most $r$ selects $W\in\Set_r(d)$ and returns
the single bit $\ind[A\cap W\ne\varnothing]$ for the unknown target
$A$. A system with many equations returns just one bit. At degree one
the allowed sets are affine subspaces and the empty set. We count
oracle calls. All computation between calls is free, and we give
efficient algorithms for preparing and decoding the main query lists.

The observer knows $D$ and a disjoint set $\Cand$ of candidates.
The promise is
\begin{equation}\label{eq:promise}
           A=D\quad\text{or}\quad A=D\cup\{p\},\qquad p\in\Cand.
\end{equation}
Decision asks which alternative holds. Reconstruction must output
either the baseline symbol or the added point, including all its
coordinates. A batch is a list fixed before its answers arrive.
Randomized algorithms halt almost surely on each target, and the
error bound holds separately for every target. A query budget is a
worst-case bound over targets and random choices. We also use
$\E T_D$, the expected number of queries on $D$ alone.

\begin{theorem}[Adjacent degrees]\label{thm:main}
Fix a prime power $q$ and an integer $n\ge2$. For each $m\ge1$ put
\[
 Q=q^m,\qquad k=2^n,\qquad
 d=m n\left(k+\binom{k+1}{2}\right).
\]
There are explicit $D,\Cand\subseteq\F_q^d$ as in \eqref{eq:promise}
with $|\Cand|\ge (1-Q^{-1})Q^{nk}$. Every target is in $\Set_n(d)$
and has a description by at most $d$ equations.
\begin{enumerate}
\item For $0\le\eps<1/2$, any randomized decision algorithm with
error at most $\eps$ using queries of degree at most $n-1$ satisfies
\begin{equation}\label{eq:weak}
               \E T_D\ \ge\ (1-2\eps)\frac{Q}{(n-1)^2}.
\end{equation}
There is no restriction on adaptivity or the number of equations.
\item At degree at most $n$, exact deterministic reconstruction uses
one batch of $(q-1)(nk+1)m$ single-equation queries. Given a basis and
multiplication table for $\F_Q$ over $\F_q$, the list and the decoding
algorithm take polynomial time in $m$ for fixed $q,n$.
\item For $0\le\eps<1/2$, even with arbitrary query sets,
reconstruction with error at most $\eps$ requires a budget of at least
$\log_2((1-\eps)(|\Cand|+1))$.
\end{enumerate}
For $q=2$ the dimension and equation bound can both be reduced to
$mnk(k+1)/2$.
\end{theorem}

In particular, the reconstruction budget at degree $n$ has optimal
linear order. For any sufficiently large prescribed dimension $d'$,
use $m=\lfloor d'/[n(k+\binom{k+1}{2})]\rfloor$ and fix the remaining
coordinates to zero. Restricting a query to that slice cannot increase
its degree. The extra linear equations respect the bound of $d'$
equations. Thus the exponential gap holds in every sufficiently large
dimension. The promise is essential to the reconstruction algorithm.

\subsection{What changes at the higher degree?}

On the same target family, randomization reduces the cost of
decision from linear to constant for any fixed positive error
below $1/2$. Write $B=m\lceil(q-1)/2\rceil$.

\begin{theorem}[Decision at degree $n$]\label{thm:decision}
Let $T_{\rm det}$ be the minimum worst-case number of degree-at-most-$n$
queries for deterministic decision on the family of
Theorem~\ref{thm:main}. Then
\[
\begin{aligned}
 T_{\rm det}&=B &&\text{if $q$ or $m$ is even, or if $m=1$},\\
 B\ \le\ T_{\rm det}&\le (3m-1)(q-1)/4
    &&\text{if $q$ and $m$ are odd and $m\ge3$}.
\end{aligned}
\]
For $0<\eps<1/2$, a randomized batch of at most
$R_q\lceil\log_q(1/\eps)\rceil$ queries suffices, with
$R_q=q/2$ for even $q$ and $R_q=q-1$ for odd $q$. It never
errs on $D$ and has error at most $\eps$ on each extension.
All these upper bounds use single-equation queries in one batch.
\end{theorem}

Section~\ref{sec:binary} attains the exact information bound of
$nkm$ bits on a different binary family. Section~\ref{sec:quadratic}
gives two quadratic constructions, one allowing more general weak
tests and the other reducing dimension. Section~\ref{sec:scope}
compares our explicit decoder with an existence argument for
arbitrary known baselines.

\Needspace{9\baselineskip}
\subsection{Method and related work}

\paragraph{Witnesses and certificates.}
Kawachi, Rossman and Watanabe~\cite{KRW} study finding a witness
in a hidden nonempty set by, among other methods, intersection
queries. Here a witness in the known part gives no information.
View the answers to the allowed queries as a Boolean vector.
For query degree at least one, singleton tests distinguish all
targets, so decision on these vectors is a partial Boolean function. A cover
of the extensions by tests missing $D$ is a certificate at $D$.
The fractional version is the fractional certificate program
of~\cite[Definition~12]{CG}. As in the randomized verification
argument of Aaronson~\cite[proof of Lemma~5 in the author's version]{Aar},
we follow the transcript on a fixed input. We keep separate track
of the expected cost there and the errors on both sides.

\paragraph{Finite-field generalized inner product.}
The lower bound uses the multiparty discrepancy method of Babai,
Nisan and Szegedy~\cite{BNS}. For the finite-field sum of column
products, Babai, Hayes and Kimmel~\cite{BHK} already give the
cylinder intersection estimate underlying our argument. Related
finite-field calculations appear in Ford and G\'al~\cite[Theorem~4.9]{FG},
Yang and Zhang~\cite[Section~3.2]{YZ} and Wang and Wu~\cite[Lemmas~17--18]{WW}.
We give the bounded complex factor calculation in
Section~\ref{sec:cover} because a pulled-back system is a sum of
such products after character expansion.

\paragraph{From correlation to systems.}
This passage is familiar from extractors and dispersers for varieties.
See Dvir~\cite[Theorem~8.2 in the author's version]{Dvir}, Li and
Zuckerman~\cite[Lemma~42]{LZ}, and Golovnev, Kulikov and
Williams~\cite[Section~5.2 in the full version]{GKW}. Alrabiah
et al.~\cite[Corollary~3 on p.~38:17]{AGMR} establish extraction
by random low-degree polynomials for Boolean variety sources
under a min-entropy condition.

\paragraph{The target constraint.}
A bound on the size of a test avoiding a level does not by itself
give a degree-$n$ description of every one-point extension.
If the baseline is $F=0$, the natural equations
$(x_i-a_i)F=0$ for adjoining $a$ can cost one extra degree.
We expose products within each block to save that degree.
After substitution the ordinary degree of a test may rise, but
each monomial of a weaker test still misses an entire block.
Thus the same coordinates preserve the coverage estimate, encode
the target, and give a decoder using one equation per query.

\paragraph{Finite-field tools.}
The decision lower bound uses a polynomial supported on the baseline.
For the general use of reduced polynomials to control support on
grids, see Bishnoi et al.~\cite{BCPS}. Here a separate weight for
each block and each field conjugate records the cost of the exposed
products. In the quadratic case we use a bilinear incidence estimate
related to Vinh~\cite[Theorem~2.2 in the preprint]{Vinh} and,
for a different construction, a special case of classical
exponential-sum estimates~\cite{CoulterOdd,CoulterEven}. Proofs of the
estimates used below are included.

\section{Queries that miss the baseline}\label{sec:cover}

\subsection{The cost of distinguishing one-point extensions}

Call $W$ useful if $W\cap D=\varnothing$. Its coverage is the
fraction of candidates it contains. The following lemma also allows
a nonuniform distribution on the candidates.

\begin{lemma}[Baseline transcript]\label{lem:transcript}
Suppose $\nu$ is a probability distribution on $\Cand$. Assign
nonnegative costs $c(W)$ to the allowed queries so that
$\nu(W\cap\Cand)\le\mu c(W)$ for each useful query, where $\mu>0$.
A decision algorithm with error at most $\eps<1/2$ has expected cost
on $D$ at least $(1-2\eps)/\mu$. If its cost on $D$ is always at most
$T$, then
\[
             T\ge\frac{1-2\eps}{(1-\eps)\mu}.
\]
\end{lemma}
\begin{proof}
Fix all the random choices and follow the queries on $D$. Write $U$
for the union of useful queries on this path, $C$ for the total path
cost and $E$ for the event that the algorithm answers correctly on
$D$. If $p\notin U$, every query on this path gives the same answer
on $D\cup\{p\}$ as on $D$. Induction through the transcript shows
that the outputs agree. Thus $\Pr(E,\ p\notin U)\le\eps$ for each
$p$. With $a=\Pr(E)\ge1-\eps$, integration in $p$ gives
\[
 a-\eps\le \E[\ind_E\,\nu(U\cap\Cand)]
      \le\mu\,\E[\ind_E C].
\]
The last expectation is at most $\E C$ and, under the additional
budget assumption, at most $aT$. The claims follow since
$1-\eps/a\ge (1-2\eps)/(1-\eps)$.
\end{proof}

In particular a deterministic decision algorithm must cover all
candidates by its useful baseline queries. Any such cover also gives
an exact decision algorithm in one batch. The extension is present
if and only if the batch has a positive answer.

\subsection{Correlation with a product of functions missing a block}

Let $K=\F_Q$, with $Q=q^m$. For now $k$ is any positive integer.
Take independent uniform blocks $X_i=(x_{i1},\ldots,x_{ik})\in K^k$,
$1\le i\le n$, and write $X_{-i}$ for all blocks except $X_i$. Define
\begin{equation}\label{eq:P}
 P(X)=\sum_{j=1}^k\prod_{i=1}^n x_{ij},\qquad
 \beta=1-(1-1/Q)^{n-1},\qquad \delta=\beta^{k/2^{n-1}} .
\end{equation}
A cylinder in direction $i$ is a set whose indicator is independent
of block $i$. For a complex function $f$ on $(K^k)^n$ define
\[
 \Lambda(f)=\inf\left\{\sum_\ell |c_\ell|\,:\,
 f(X)=\sum_\ell c_\ell\prod_{i=1}^n g_{\ell i}(X_{-i}),
 \quad |g_{\ell i}|\le 1\right\}.
\]
All representations here are finite. Singleton indicators admit such
products since $n\ge2$, so this quantity is finite for every $f$.

For $0$--$1$ factors, the following bound is the specialization
of the multilinear cylinder estimate in
Babai, Hayes and Kimmel~\cite[Lemma~4.2 and the proof of
Corollary~4.12 in the authors' version]{BHK}. In their terminology
the product of the factors indicates a cylinder intersection.
The probability $\beta^k$ below is the same coordinatewise
vanishing probability used there.

\begin{lemma}[Block correlation]\label{lem:correlation}
For every nontrivial additive character $\psi$ of $K$,
\[
     \big|\E_X f(X)\psi(P(X))\big|\le \delta\Lambda(f).
\]
\end{lemma}
\begin{proof}
By linearity and the triangle inequality it suffices to treat one
product $\prod_i g_i(X_{-i})$. Let $I$ be the absolute correlation.
Write $X_i^0,X_i^1$ for independent copies of a block. We claim
\begin{align}
 I^{2^{n-1}}&\le
 \E_{(X_i^0,X_i^1)_{i<n}}
 \left|\E_{X_n}\psi\left(
 \sum_{j=1}^k x_{nj}\prod_{i<n}(x_{ij}^0-x_{ij}^1)
 \right)\right| .\label{eq:cs}
\end{align}
Indeed, put the average in $X_1$ innermost. The factor $g_1$
is constant in that average. Apply Cauchy--Schwarz in the other
variables, using $|g_1|\le1$, and expand the squared inner average
with two independent copies. Conjugation negates the phase, so the
first variable in each column is replaced by the difference of its
copies. At step $i$, every surviving factor originating from $g_i$
is independent of $X_i$, even with all earlier copies held fixed.
Their product has modulus at most one. The same argument removes
it and takes the next difference. After $n-1$ steps, the remaining
factors originating from $g_n$ can be removed by the triangle
inequality outside the last average. This proves \eqref{eq:cs}.

By orthogonality the inner average is one precisely when all $k$
coefficients of the last block vanish, and is zero otherwise.
The differences are independent uniform field elements. In one
column at least one of $n-1$ differences vanishes with probability
$\beta$. Thus the right-hand side is $\beta^k$. Taking the root
and then the infimum over representations proves the lemma.
\end{proof}

\begin{lemma}[Systems of equations]\label{lem:mass}
Suppose a set $W$ of block inputs is specified by finitely many
equations of the form
\[
                 \sum_{i=1}^n u_i(X_{-i})=b
\]
in finite abelian groups, with arbitrary functions $u_i$. Then
$\Lambda(\ind_W)\le1$. In particular, let $\Phi(X)$ concatenate
separate maps of the blocks into base-field coordinates. For any
$W'\in\Set_{n-1}(d)$ in those coordinates,
$\Lambda(\ind_{\Phi^{-1}(W')})\le1$.
\end{lemma}
\begin{proof}
Collect the equations in their direct product group $G$. Write
$\widehat G$ for its character group. Orthogonality gives
\[
  \ind_W(X)=\frac{1}{|G|}\sum_{\chi\in\widehat G}
          \overline{\chi(b)}\prod_i\chi(u_i(X_{-i})).
\]
The absolute coefficients sum to one, regardless of $|G|$.
For the second assertion assign each monomial in each equation to
one block it misses. Such a block exists since its degree is below
$n$ and each coordinate depends on only one block. Collect terms
with the same assigned block in the additive group of the equations.
\end{proof}

\begin{proposition}[Coverage of a missing level]\label{prop:levels}
For $c\in K$ let $D_c^0=\{X:P(X)=c\}$, and put
$\rho_c=\Pr[P(X)\ne c]$. Then
\[
 \rho_c=
 \begin{cases}
 (Q-1+\beta^k)/Q, & c\ne0,\\
 (1-1/Q)(1-\beta^k),& c=0 .
 \end{cases}
\]
If $W$ misses $D_c^0$, its density on the whole block space is at
most $(Q-1)\delta\Lambda(\ind_W)$. Consequently, under an injective
separate lift with all points off this level on the lifted graph as
candidates, any randomized decision algorithm of error $\eps<1/2$
using degree at most $n-1$ satisfies
\begin{equation}\label{eq:levels}
              \E T_D\ge
        \frac{(1-2\eps)\rho_c}{(Q-1)\delta}.
\end{equation}
\end{proposition}
\begin{proof}
Given the first $n-1$ blocks, $P$ is a linear form in the last.
It is identically zero with probability $\beta^k$, and otherwise
uniform. This gives both densities. For a nontrivial $\psi$,
\[
  0=Q\,\E[\ind_W\ind_{D_c^0}]
    =\E\ind_W+
       \sum_{\lambda\in K^\times}\psi(-\lambda c)
          \E[\ind_W\psi(\lambda P)] .
\]
Each summand has modulus at most $\delta\Lambda(\ind_W)$ by
Lemma~\ref{lem:correlation}. Divide the density bound by $\rho_c$
to get the fraction of candidates hit. Apply
Lemmas~\ref{lem:mass} and~\ref{lem:transcript} with the uniform
distribution and unit query cost.
\end{proof}

The same argument gives a weighted version for arbitrary tests.
For each query
$W'$ charge at least $\Lambda(\ind_{\Phi^{-1}(W')})$. The same
right-hand side in \eqref{eq:levels} bounds expected total cost.
For example, a disjoint union of $b$ permitted tests can be charged
$b$, by adding their indicators. The charge here is a separate
cost model. A union of allowed query sets need not itself be an
allowed query of the same degree.

\section{Keeping the targets and the decoder at the same degree}
\label{sec:lift}

\subsection{A separate lift of each block}

Choose a basis of $K$ over $\F_q$ and display each field element
by its $m$ coordinates. A $K$-valued expression has visible degree
at most $r$ if each of its coordinates is given by a polynomial of
degree at most $r$ in the displayed coordinates. Multiplication in
$K$ is bilinear over $\F_q$. A $K$-valued equation of visible
degree at most $r$ therefore gives $m$ base-field equations of
that degree.

Retain the entries $x_{ib}$ and display the additional coordinates
\begin{equation}\label{eq:graph}
           u_{i,bj}=x_{ib}x_{ij},\qquad 1\le b\le j\le k .
\end{equation}
Use $u_{i,jb}=u_{i,bj}$ when the indices are reversed. Denote
the resulting map by $\Phi$ and its image by $\Gamma$. The map is
injective, its blocks are separate, and \eqref{eq:graph} defines
$\Gamma$ by $mn\binom{k+1}{2}$ quadratic equations. For $q=2$,
squaring in $K$ is base-field linear, so we can omit all diagonal
entries and evaluate them from $x_{ib}$ whenever needed. The remaining graph equations and the retained raw entries
still specify a unique lifted point for each input.

In the displayed variables define
\begin{equation}\label{eq:FH}
 F=P-1,\qquad
 H_{ib}=\sum_{j=1}^k u_{i,bj}\prod_{h\ne i}x_{hj}-x_{ib}
       \qquad(1\le i\le n,\ 1\le b\le k).
\end{equation}
They have visible degree at most $n$. On $\Gamma$ we have
\begin{equation}\label{eq:factor}
                   H_{ib}=x_{ib}F .
\end{equation}
This equality on the graph is the reason for displaying the
products. In the raw coordinates the right side has formal
degree $n+1$.

\begin{lemma}[Adjoining one point]\label{lem:adjoin}
Let $D$ and $\Cand$ be the parts of $\Gamma$ where $F=0$ and
$F\ne0$, respectively. All the targets in \eqref{eq:promise}
are defined by at most $d$ base-field equations of degree at most
$n$, where $d$ is the number of displayed base-field coordinates.
One batch of $(nk+1)m(q-1)$ single-equation queries of degree at
most $n$ reconstructs the target.
\end{lemma}
\begin{proof}
Keep the graph equations for every target. For $D$ add $F=0$.
For the extension by $\Phi(a)$ add instead
\[
                   H_{ib}-a_{ib}F=0\qquad\text{for every }i,b.
\]
By \eqref{eq:factor}, off $D$ on the graph these equations hold
exactly at $X=a$. The number of additional base-field equations
is at most $mnk$, the number of raw coordinates.

For each base-field coordinate $z$ of $F$ and of each $H_{ib}$,
ask the $q-1$ queries $z=t$ with $t\in\F_q^\times$. Every test
misses $D$. A group of negative answers records a zero coordinate,
and a positive answer identifies the coordinate value. If all
answers are negative, output the baseline. Otherwise, the answers
give the values of $F$ and all $H_{ib}$ at the added point. Divide
each $H_{ib}$ by the nonzero value of $F$ and use \eqref{eq:graph}
to recover all remaining coordinates.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use Lemma~\ref{lem:adjoin} with $k=2^n$. The dimension follows
by counting coordinates. Proposition~\ref{prop:levels} at $c=1$
gives $|\Cand|=\rho_1Q^{nk}$ and $\rho_1\ge (Q-1)/Q$. Since
\[
             \delta=\beta^2\le (n-1)^2/Q^2,
\]
substitution into \eqref{eq:levels} proves \eqref{eq:weak}.
The batch construction uses only field arithmetic and coordinate
projections. In the given representation even the fully expanded
polynomials have polynomial size in $m$ for fixed $n,q$, and can
be computed by successive bilinear multiplications in polynomial
time. Field division can be performed by solving a linear system.

For the information bound, fix the randomness of any reconstruction
algorithm with budget $T$. A binary tree of depth $T$ has at most
$2^T$ leaves. Each leaf is correct on at most one target, so the
number of correct outputs, summed over the targets and averaged
over the random choices, lies between $(1-\eps)(|\Cand|+1)$ and
$2^T$. This proves the budget bound.
\end{proof}

\begin{example}\label{ex:small}
Take $q=n=m=2$. Then $k=4$, and omitting the diagonal entries
leaves $d=40$. There are $4^8=65\,536$ points on the graph.
Exactly $16\,320$ belong to $D$ and $49\,216$ are candidates.
The decoder reads two bits of $F$ and sixteen bits from the eight
$H_{ib}$. The first two bits alone solve decision, and Theorem~\ref{thm:decision}
shows that no deterministic quadratic decision algorithm can use fewer
than two queries in the worst case. The information
bound for exact reconstruction is sixteen bits. Section~\ref{sec:binary}
attains the information bound for a different choice of graph and
baseline.
\end{example}

\section{Deterministic and randomized decision}\label{sec:decision}

The reconstruction batch already gives a deterministic decision
algorithm using just the $m(q-1)$ tests of $F$. To see what even
adaptive systems can save, we first turn any decision tree into
one polynomial function supported on the level $P=1$.

\subsection{The cost of a polynomial supported on a level}

Use the coordinates of Section~\ref{sec:lift}. For $1\le i\le n$,
$1\le a\le k$ and $0\le j<m$, introduce the functions
\[
             z_{iaj}=x_{ia}^{q^j}.
\]
Indices $j$ are cyclic modulo $m$. In polynomials over $K$ replace
$z_{iaj}^q$ by $z_{ia,j+1}$ until every exponent is below $q$.
This gives a unique reduced representative of every function on the
raw space. Indeed, by base-$q$ expansion the reduced monomials are
exactly the monomials in the $x_{ia}$ with individual exponents
below $Q$. Their independence as functions follows from the univariate
root bound by induction on the number of variables, and their count
is the dimension of the function space over $K$.

For any exponent array $e$ assign the monomial $z^e$ the weight
\begin{equation}\label{eq:weight}
             \wt(e)=\sum_{i,j}
             \left\lceil\frac{\sum_a e_{iaj}}{2}\right\rceil .
\end{equation}
Two entries can be counted together only within one block and
one conjugate. This restriction is crucial for the lower bound.

\begin{lemma}\label{lem:weight}
A polynomial of visible degree at most $s$, restricted to the
graph and written in reduced form, has all monomials of weight
at most $s$.
\end{lemma}
\begin{proof}
By the nondegenerate trace pairing, each coordinate of $x$ is
$\Tr_{K/\F_q}(cx)$ for some $c\in K$. Expanding the trace gives
a linear combination of conjugates. Applied to a product
$x_{ib}x_{ia}$, this gives pairs of conjugates with the same $i,j$.
Each displayed coordinate thus uses only monomials of weight at
most one. Weight is subadditive under multiplication. Removing
$q$ copies at a reduction step saves at least $\lfloor q/2\rfloor$
units of weight, and inserting one copy costs at most one, even
when $m=1$. Reduction cannot increase the bound.
\end{proof}

\begin{lemma}[Support on the unit level]\label{lem:support}
Suppose $k\ge 2n$ and a nonzero reduced polynomial function $f$
vanishes wherever $P\ne1$. Every monomial in its highest total
degree part has weight at least $mn\lceil(q-1)/2\rceil$.
\end{lemma}
\begin{proof}
Let $R$ be the highest homogeneous part of the reduced polynomial
in the $z$ variables, with ordinary total degree $s$. Put
\[
       P_j=\sum_{a=1}^k\prod_{i=1}^n z_{iaj}.
\]
Since $P_j=P^{q^j}$ as functions, $(P_j-1)f=0$ for every $j$.
Every actual reduction strictly lowers ordinary total degree.
Consequently the degree $s+n$ terms in this identity give
\begin{equation}\label{eq:trunc}
               P_j R=0\quad\text{in }\quad
               K[z]/(z_{iaj}^{q}:i,a,j).
\end{equation}
In this quotient $R$ is still nonzero since each exponent is
strictly below $q$. We set the $q$th powers to zero only for the
top-degree calculation. The original identities are identities of
functions and use the cyclic reduction rule.

Fix one monomial of $R$ and one $j$. Hold its exponents outside
$j$ fixed, and in layer $j$ write
\[
 t_a=\min_i e_{iaj},\qquad b_{ia}=e_{iaj}-t_a,\qquad
 r_a=\max_i b_{ia}.
\]
Group all terms of $R$ having these same outside exponents and
the same array $b$. Multiplication by the $a$th term of $P_j$
increments $t_a$ by one or kills the monomial. The fixed data are
preserved in every surviving term, so distinct groups cannot cancel
against each other. Removing the fixed factors identifies our group
with a nonzero homogeneous polynomial $G$ of degree
$\ell=\sum_a t_a$ killed by $T_1+\cdots+T_k$ in
\[
                   K[T_1,\ldots,T_k]/(T_a^{q-r_a}:1\le a\le k).
\]
For every $a$, the largest $T_a$-exponent in $G$ must be
$q-1-r_a$. Otherwise multiplication by $T_a$ produces a higher
power with a nonzero coefficient that none of the other summands
can produce. Since $G$ is homogeneous, the degree $\ell$ of
\emph{each} of its monomials dominates this maximum for every $a$.
Thus $\ell\ge q-1-r$ with $r=\min_a r_a$.

If $r=0$, each row in this layer has exponent sum
$\sum_a b_{ia}+\ell\ge q-1$. Its contribution to the weight is
at least $\lceil(q-1)/2\rceil$. If $r\ge1$, the layer has total
degree at least
\[
      \sum_a r_a+n\ell\ \ge\ n(q-1)+(k-n)r\ \ge\ nq.
\]
Its weight is then at least $nq/2\ge n\lceil(q-1)/2\rceil$.
Summing the layer bounds over all $j$ proves the claim.
\end{proof}

\subsection{Proof of the decision bounds}

\begin{proof}[Proof of Theorem~\ref{thm:decision}]
Consider the useful queries on the deterministic baseline path.
Fix $X_*$ with every block equal to the first coordinate vector,
so $P(X_*)=1$. From each useful system choose one defining polynomial
nonzero at $\Phi(X_*)$. Take the product of the chosen polynomials
and restrict it to the graph. The result is nonzero at $X_*$.
Every point with $P\ne1$ must be covered by a useful query, so
at that point at least one chosen factor vanishes. If the path
uses $T$ queries, the visible product has degree at most $nT$.
Lemmas~\ref{lem:weight} and~\ref{lem:support} apply because
$2^n\ge2n$. Hence
\[
              nT\ge mn\lceil(q-1)/2\rceil .
\]

For the upper bounds, observe that $F^2$ has a
representative of visible degree at most $n$ on the graph, namely
\begin{equation}\label{eq:square}
         F^2=\sum_{a,b=1}^k\prod_{i=1}^n u_{i,ab}-2P+1.
\end{equation}
The pairs in this sum are ordered. Each query below uses this
representative for the field square of $F$. Its values outside
the graph cannot affect any answer under the promise.

If $q$ is even, write a base coordinate of $F$ as
$z=\Tr_{K/\F_q}(cF)$. Then $z^2=\Tr_{K/\F_q}(c^2F^2)$. Partition
the nonzero values into pairs and one singleton. A pair $\{a,b\}$
is tested by $z^2-(a+b)z+ab=0$, and the singleton by an equality.
This uses $\lceil(q-1)/2\rceil$ tests per coordinate.

If $q$ is odd and $m$ even, let $L=\F_{q^{m/2}}\subset K$.
Every element of $L^\times$ is a square in $K$ since its order
divides $(Q-1)/2$. Choose a nonsquare $\nu\in K^\times$. The
subspace $\nu L$ contains no nonzero square, so $F=0$ exactly
when $F^2$ projects to zero in $K/\nu L$ as a vector space.
Test each of the $m/2$ quotient coordinates against each of the
$q-1$ nonzero values.

If $q$ and $m$ are odd, write $m=2s+1$. Choose a power basis
$1,\theta,\ldots,\theta^{2s}$ of $K$ over $\F_q$, and let
$f_i$ and $g_i$ denote the coefficients of $\theta^i$ in $F$
and $F^2$, respectively. They are linear projections of the two
field values, so we may use this basis regardless of the displayed
basis. For $i>s$, test $f_i$ against every nonzero value.
For each $0\le i\le s$, partition $\F_q^\times$ into pairs and
ask, for each pair $\{a,b\}$, the single equation
\begin{equation}\label{eq:pair}
                   g_{2i}-(a+b)f_i+ab=0 .
\end{equation}
All these queries miss $D$. If the highest nonzero coefficient
of $F$ has index $i>s$, one of the first tests succeeds. Otherwise
the polynomial representing $F$ has degree $i\le s$, so its
square has degree $2i<m$ and needs no reduction by the minimal
polynomial of $\theta$. Thus $g_{2i}=f_i^2$ at this index and the
pair containing $f_i$ succeeds. We need this identity only at the
highest nonzero index, and every test is fixed in advance. The
cost is
\[
          s(q-1)+(s+1)(q-1)/2=(3m-1)(q-1)/4 .
\]
This equals $B$ when $m=1$.

Finally take $\lceil\log_q(1/\eps)\rceil$ independent uniform
base-field linear functionals on $K$. Test each value on $F$
for being nonzero, using the pair construction for even $q$ and
all nonzero scalar equalities for odd $q$. Each nonzero $F$ is
sent to zero with probability $1/q$ per functional. The chance
of missing the extra point is at most $\eps$, and the baseline
always gives negative answers.
\end{proof}

\section{Exact reconstruction at the binary information bound}
\label{sec:binary}

The decoder in Section~\ref{sec:lift} reads a common multiplier $F$
in addition to all the products $x_{ib}F$. In characteristic two
we can arrange for the received products themselves to determine
the multiplier. This requires changing both the level and the lift.

\begin{theorem}\label{thm:binary}
Let $q=2$, $n\ge2$, $m\ge2$, $Q=2^m$ and $k=2^n$. In dimension
$d=mn(k+k^2)$ there is a family of the form \eqref{eq:promise}
with each target defined by at most $d$ equations of degree at
most $n$. The exact deterministic reconstruction complexity is
$nkm$ even with unrestricted query sets. One batch of $nkm$
single-equation queries of degree at most $n$ attains it. Every decision algorithm with
error at most $\eps$ using queries of degree at most $n-1$ satisfies
\[
              \E T_D\ge (1-2\eps)\frac{Q}{2(n-1)^2}
              \qquad(0\le\eps<1/2).
\]
\end{theorem}
\begin{proof}
Use $P$ from \eqref{eq:P} and put $r_i=2^{i-1}$. Retain all
raw coordinates and display the ordered products
\[
        u_{i,bj}=x_{ib}x_{ij}^{r_i}\quad(1\le b,j\le k).
\]
These equations are quadratic because each Frobenius power is
$\F_2$-linear. On this graph take $D$ to be $P=0$ and take all
remaining graph points as candidates. Put
\[
       Y_{ib}=\sum_{j=1}^k u_{i,bj}\prod_{h\ne i}x_{hj}^{r_i}.
\]
Then $Y_{ib}=x_{ib}P^{r_i}$ on the graph, and the displayed
formula has degree at most $n$. For the extension at $a$, keep the
graph equations and impose $Y_{ib}-a_{ib}P^{r_i}=0$ for all $i,b$.
This gives exactly the required target and respects the degree
and equation bounds. Indeed $P^{r_i}$ uses a linear Frobenius
map on the value of $P$, and the extra equations on the graph
are precisely $(x_{ib}-a_{ib})P^{r_i}=0$.

Test each binary coordinate of each $Y_{ib}$ for equality to one.
All coordinates vanish on $D$. For an extension, the answers
therefore form the array $Y$ at the added point $X$. Compute
\[
      P(Y)=P(X)^{1+\sum_i r_i}=P(X)^{2^n}.
\]
Indeed the product in each column acquires the same multiplier.
The inverse of the $n$-fold Frobenius automorphism gives $P(X)$
on an extension. This value is nonzero. If the received array
is zero, output the baseline.
Otherwise divide row $i$ by $P(X)^{r_i}$, then compute the
displayed products.

By Proposition~\ref{prop:levels}, $|\Cand|=\rho_0 Q^{nk}$. Since
$Q\ge4$,
\[
       \beta^k\le \exp\big(-2^n(3/4)^{n-1}\big)\le e^{-3},
       \qquad
       \rho_0\ge (3/4)(1-e^{-3})>1/2 .
\]
Thus $|\Cand|+1>2^{mnk-1}$, which forces at least $mnk$ bits by
the leaf count in Theorem~\ref{thm:main}. The weak-query bound
follows from \eqref{eq:levels} and $\delta\le (n-1)^2/Q^2$.
\end{proof}

\section{Two quadratic constructions}\label{sec:quadratic}

For $n=2$ we can strengthen the class of weak tests or reduce the
dimension used to obtain an exponential bound. We give separate
constructions for these two purposes.

\subsection{A larger class of tests on two blocks}

Use Section~\ref{sec:lift} with $n=2$, $k=3$, and write the blocks
as $x,y$. Put $U=K^3\setminus\{0\}$, $N=Q^3-1$ and $a=Q^2$.
The baseline on the graph is $x\cdot y=1$. Restrict the candidates
to the pairs in $U^2$ with $x\cdot y\ne1$. Each nonzero $x$ has
exactly $a$ neighbors on the level, so there are $N(N-a)$ candidates.

Allow any query whose restriction to the graph over $U^2$ is
a union $\bigcup_\ell S_\ell\times T_\ell$ in which the $S_\ell$
are pairwise disjoint and the $T_\ell$ are pairwise disjoint.
This includes all affine systems. Indeed their equations on the graph
combine to give a vector equality $f(x)=g(y)$ by moving the second
block to the other side. Matching fibers of $f$ and $g$ give the
required rectangles.

\begin{proposition}\label{prop:rectangles}
For the tests just described, decision with error $\eps<1/2$
requires
\[
              \E T_D\ge (1-2\eps)(1+Q)(1-a/N).
\]
The targets have quadratic descriptions in $18m$ coordinates
($12m$ for $q=2$) with at most that many equations. One batch
of $7m(q-1)$ quadratic single-equation queries reconstructs them.
\end{proposition}
\begin{proof}
Let $M$ be the real incidence matrix $M_{xy}=\ind[x\cdot y=1]$
on $U^2$. Its row and column sums equal $a$. Two independent
vectors have $Q$ common neighbors, and distinct proportional
vectors have none. Hence
\[
                   MM^{\mathsf T}=a I+Q(J-B),
\]
where $J$ is all ones and $B$ has all-ones blocks on the classes
of proportional vectors and zeros elsewhere. Since $B$ is positive
semidefinite, the norm of $M$ off the constants is at most $\sqrt a$.

Suppose $S\times T$ avoids the level. Set $s=|S|$, $t=|T|$.
Subtract the means from the two indicator vectors and use this
norm bound to obtain
\[
 \frac{a}{N}st\le\sqrt{a}\sqrt{st}\sqrt{(1-s/N)(1-t/N)}
                  \le\sqrt{a}\sqrt{st}\,(1-\sqrt{st}/N).
\]
The second inequality follows from $s+t\ge2\sqrt{st}$. Thus
$\sqrt{st}\le N/(1+\sqrt a)$. For a useful query, every rectangle
avoids the level. Writing $s_\ell,t_\ell$ for the respective sizes,
disjointness on each side gives
\[
        \sum_\ell s_\ell t_\ell
        \le\frac{N}{1+\sqrt a}\sum_\ell\sqrt{s_\ell t_\ell}
        \le\frac{N^2}{1+\sqrt a}.
\]
Divide by $N(N-a)$ and apply Lemma~\ref{lem:transcript}.
The target and reconstruction claims follow from
Lemma~\ref{lem:adjoin}, which allows arbitrary $k$.
\end{proof}

\subsection{A smaller space for affine queries}

A different construction uses two hyperplanes in an extension field.
The trace conditions let us keep a quadratic description after
adjoining a point, with no additional product coordinates.

\begin{theorem}\label{thm:compact}
Let $m\ge7$ be odd, $Q=q^m$ and $d=2(m-1)$. There is an explicit
family as in \eqref{eq:promise} whose targets are defined by at most
$d$ quadratic equations. A single quadratic equation over $\F_q$ decides the promise.
One batch of $(m-1)(q-1)$ single-equation quadratic queries
reconstructs the target. For affine queries and error $\eps<1/2$,
\begin{equation}\label{eq:compact}
            \E T_D\ge\frac{1-2\eps}{2}
                 \left(\frac{\sqrt Q}{q^{5/2}}-1\right).
\end{equation}
In particular this is $\Omega_{q,\eps}(q^{d/4})$ for fixed $q,\eps$.
\end{theorem}

\begin{proof}
Write $\Tr=\Tr_{K/\F_q}$ and choose $w\in K$ with $\Tr(w)=1$.
Define
\[
 \begin{aligned}
 L(z)&=\Tr(wz),& V&=\ker L,& W&=\ker\Tr,\\
 \pi(z)&=z-w\Tr(z),& h(x)&=x^{q^2}-x. &&
 \end{aligned}
\]
The ambient space is $V^2$ in base-field coordinates. The map
$\pi$ is a projection onto $W$. Also $h$ maps $K$ into $W$ with
kernel $\F_q$ since $m$ is odd. As $L(1)=1$, the restriction
$h:V\to W$ is a linear isomorphism. The normalization by $w$
also works when the characteristic divides $m$.

\paragraph{Targets and measurements.}
For $(x,y)\in V^2$ set
\begin{equation}\label{eq:compact-id}
       F=y-x^{q+1},\qquad
       H=x^{q^2}y-xy^q=x^{q^2}F-xF^q .
\end{equation}
Both $F$ and $H$ have degree at most two over $\F_q$, since
$q$-power Frobenius is linear over this field. The identity
follows by cancellation of $x^{q^2+q+1}$. Take $D=\{F=0\}$ and
$\Cand=\{F=1\}$. For $(a,b)\in\Cand$, its extension is given by
\begin{equation}\label{eq:compact-extension}
               F^q-F=0,\qquad \pi(H)=h(a)L(F).
\end{equation}
In particular, $F^q-F$ is still quadratic, and has trace zero by
Frobenius invariance. Both equations take values in $W$, so together
they use $2(m-1)$ scalar equations. The baseline itself takes at most $m$.
On a solution, $F=t\in\F_q$, so $\pi(H)=t h(x)$ and $L(F)=t$.
Every point of $D$ satisfies the equations. If $t\ne0$ then
$h(x)=h(a)$ and $x=a$. Since $y-b=t-1$ belongs to both $V$ and
$\F_q$, it vanishes. The converse follows by substitution.

The single scalar equation $L(F)=1$ misses $D$ and contains every
candidate since $L(1)=1$. Equivalently the equation is
$-L(x^{q+1})=1$, as $y\in V$. Although this test can also contain
points outside the two levels, none can occur in a promised target.
For reconstruction,
test every coordinate of $\pi(H)$ in a basis of $W$ against all
nonzero scalars. It vanishes on $D$ and equals $h(a)$ at an added
point. This is nonzero since $a=0$ would give $b=1\notin V$.
Apply $h^{-1}$ and recover $b=a^{q+1}+1$.

\paragraph{A complete quadratic sum.}
Fix a nontrivial additive character $\chi$ of $\F_q$. For
$\alpha\in K^\times$ and $\gamma\in K$ we claim
\begin{equation}\label{eq:sum}
   \left|\sum_{x\in K}\chi\big(\Tr(\alpha x^{q+1}+\gamma x)\big)
          \right|\le\sqrt{qQ}.
\end{equation}
Square the modulus, write the two inputs as $x+z,x$, and sum
first in $x$. The linear part in $x$ inside the trace is
$\alpha z^q x+\alpha z x^q$. By trace invariance and orthogonality
the inner sum vanishes unless
\[
         \alpha z^q+(\alpha z)^{q^{m-1}}=0,
     \quad\text{equivalently}\quad
         \alpha^q z^{q^2}+\alpha z=0.
\]
Ratios of nonzero solutions are fixed by $q^2$-power Frobenius,
hence lie in $\F_q$. At most $q$ shifts contribute, each with
modulus $Q$. This proves \eqref{eq:sum}.

\paragraph{Comparing the two levels.}
To represent a character of $V^2$, extend it to $K^2$
using an $\F_q$-linear complement. The characters of $K$ are
exactly $x\mapsto\chi(\Tr(ux))$ since the trace pairing makes
these $Q$ characters distinct. Thus every character of $V^2$ has the form
$\chi(\Tr(ux+vy))$ for $u,v\in K$ by the trace pairing.
Let $S_t(u,v)$ be its sum on $F=t$, for $t=0,1$. Substituting
$y=x^{q+1}+t$ leaves the conditions $L(x)=0$ and
$L(x^{q+1})=-t$. Expanding both by orthogonality yields
\[
 S_t(u,v)=\frac1{q^2}\sum_{r,s\in\F_q}
 \chi\big(\Tr(vt)+st\big)
 \sum_{x\in K}\chi\big(\Tr((v+sw)x^{q+1}+(u+rw)x)\big).
\]
When $v+sw=0$, the inner sum vanishes unless also $u+rw=0$.
Such a simultaneous cancellation occurs for a unique pair $r,s$
exactly for a trivial character on $V^2$. Its prefactor inside
the sum is one for both $t$. By \eqref{eq:sum} we obtain
\[
     \left|S_t(u,v)-\frac{Q}{q^2}\ind[u,v\in\F_q w]\right|
          \le\sqrt{qQ}.
\]
In particular $|\Cand|\ge Q/q^2-\sqrt{qQ}>0$, and every character
has a difference of sums between the levels of modulus at most
$2\sqrt{qQ}$.

An affine system on $V^2$ has an indicator that is a sum of
characters with absolute coefficients summing to at most one,
by orthogonality applied to its vector of linear equations. Thus
the numbers of points it contains from the two levels differ by
at most $2\sqrt{qQ}$. A useful affine query contains no point
of $D$, hence covers at most $2\sqrt{qQ}$ candidates. Dividing
by the lower bound on $|\Cand|$ and applying
Lemma~\ref{lem:transcript} gives \eqref{eq:compact}.
\end{proof}

The dimensions in Theorem~\ref{thm:compact} are successive multiples
of four starting at twelve. Fixing up to three additional coordinates
to zero extends the order of the lower bound to all $d\ge12$.

\begin{corollary}[Binary optimality in the smaller space]\label{cor:balance}
For $q=2$ in Theorem~\ref{thm:compact} one can choose $w$ so that
$|D|=|\Cand|=2^{m-2}$. The $m-1$ binary queries then attain
the exact deterministic reconstruction complexity even when
arbitrary query sets are allowed.
\end{corollary}
\begin{proof}
Choose $t\in W=\ker\Tr$ with $\Tr(t^3)=1$. To see existence,
the polar form of $x\mapsto\Tr(x^3)$ is
\[
   (x,y)\longmapsto\Tr(x^2y+xy^2)
        =\Tr\big((x^2+x^{2^{m-1}})y\big).
\]
Its radical is $\F_2$, since $x^2+x^{2^{m-1}}=0$ is equivalent
to $x^4=x$ and $m$ is odd. As $\Tr(1)=1$, $W$ is a complement
to this radical. The restriction to $W$ is therefore nondegenerate,
so the quadratic form cannot vanish identically on $W$.
One can find $t$ by testing a basis of $W$ and sums of two basis
vectors.

Take $w=t^3$ and $z=t^{-1}$. Then $L(z)=\Tr(t^2)=0$, so translation
by $z$ permutes $V$. For each $x\in V$,
\[
       L((x+z)^3)-L(x^3)=\Tr\big((tx)^2+tx+1\big)=1 .
\]
Half of $V$ thus satisfies $L(x^3)=0$ and half satisfies $L(x^3)=1$.
When $L(x^3)=j\in\F_2$, the point $(x,x^3+j)$ belongs to $V^2$
and is the unique point with this $x$ on $F=j$ there. The $2^{m-2}+1$ possible targets require $m-1$
bits by the leaf bound.
\end{proof}

\begin{example}
For $q=2$ and $m=41$ the ambient dimension is $80$.
The affine decision bound at error $1/3$ is
$(2^{18}-1)/6>43\,000$ in expectation on $D$. One scalar quadratic
equation suffices for decision. With $w$ as in
Corollary~\ref{cor:balance}, exact reconstruction costs precisely
forty queries, all of which can be quadratic and asked together.
\end{example}

\clearpage
\section{Scope of the hierarchy}\label{sec:scope}

For the family of Theorem~\ref{thm:main}, put
$M=|\Cand|+1$ and use $B,R_q$ from Theorem~\ref{thm:decision}.
Fix $q,n$ and $0<\eps<1/2$. All costs are worst-case budgets
except for the baseline expectation in the first row.

\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}lll@{}}
\toprule
Task & Degree & Guarantee \\
\midrule
Decision, error $\eps$ & $\le n-1$ &
$\E T_D\ge (1-2\eps)q^m/(n-1)^2$\\
Decision, error $\eps$ & $\le n$ &
At most $R_q\lceil\log_q(1/\eps)\rceil$\\
Deterministic decision & $\le n$ &
$B$ for even $q$, even $m$, or $m=1$\\
Deterministic decision & $\le n$ &
$[B,(3m-1)(q-1)/4]$ otherwise\\
Exact reconstruction & $\le n$ &
At most $(q-1)(nk+1)m$\\
Reconstruction, error $\eps$ & Unrestricted &
At least $\log_2((1-\eps)M)$\\
\bottomrule
\end{tabular}
\end{center}

For instance take $q=n=2$, $m=20$ and $\eps=1/3$. In dimension
$400$ the expected number of affine queries on the baseline alone
is at least $2^{20}/3$ for decision. The explicit quadratic
reconstruction batch has $180$ tests.

\subsection{A comparison for arbitrary known baselines}

The size of the reconstruction batch alone does not require the
particular graph. A general probabilistic argument gives a short
batch if we permit two equations in each query.

\begin{proposition}\label{prop:general}
Let $d,r\ge1$ and let $D$ be given by a finite list of equations of
degree at most $r$ in $\F_q^d$. There exists a deterministic batch
of $O_q(d)$ queries of degree at most $r$ that reconstructs every
target in \eqref{eq:promise}. A random batch of $O_q(d+\log(1/\eps))$ queries suffices
for error at most $\eps$ on each target, for $0<\eps<1/2$. Each
query uses two equations. The extensions need not belong to
$\Set_r(d)$.
\end{proposition}
\begin{proof}
Choose a linear combination $g$ of the defining polynomials with
independent uniform coefficients. Independently choose a uniform
linear functional $a$ and a uniform $b\in\F_q$. Ask whether the
target meets $\{z:g(z)=1,\ a(z)=b\}$. Every such query misses $D$.
For any fixed $p\notin D$ and nonzero direction $v$, the probability
that the query contains $p$ and $a(v)\ne0$ is
$\eta=(q-1)/q^3$. Indeed $g(p)$ is uniform because at least one
defining polynomial is nonzero at $p$, and the conditional
probability of $a(p)=b$ given $a$ is $1/q$.

After $J$ independent trials, the positive equations $a(p)=b$
fail to determine a fixed added point uniquely only if their
functionals all kill some $v\ne0$. The probability is at most
$(q^d-1)e^{-\eta J}$. Solve the positive equations when they
have a unique solution, and output the baseline otherwise. This
is always correct on $D$. Taking $J\ge(d\log q+\log(1/\eps))/\eta$
gives the error claim, where $\log$ denotes the natural logarithm.
Taking $J>2d\log q/\eta$ makes the failure probability summed over
all candidates less than one, which proves existence.
\end{proof}

\subsection{What the bounds require}

The separation concerns a specified intersection oracle. Its lower
bound counts calls even when the observer may choose an arbitrarily
long system in each call. It does not measure the computation needed
to answer a call. Allowing unobserved auxiliary variables could
change the degree restriction. A new variable with a
quadratic defining equation can stand for a product.

Proposition~\ref{prop:general} proves existence by a union bound.
Theorem~\ref{thm:main} constructs the list efficiently using the
known graph and only one equation per query. Both arguments use
the one-point promise. With several added points, different tests
may report different points, so even unambiguous coordinates need
not belong to a common solution. Neither argument yields a general
algorithm for reconstructing arbitrary unknown polynomial zero sets.
\clearpage
\Needspace{14\baselineskip}
\phantomsection\addcontentsline{toc}{section}{Funding}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\phantomsection\addcontentsline{toc}{section}{AI use declaration}
\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\phantomsection\end{document}